\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype,xcolor,booktabs,array}
\usepackage[unicode,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Chen's theorem for every even integer under GRH},pdfauthor={Yilin Liu},pdfkeywords={Chen's theorem, Goldbach problem, generalized Riemann hypothesis, sieve methods, explicit estimates}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ind}{\mathbf 1}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Reals}{\mathbb R}

\newcommand{\Om}{\Omega}
\newcommand{\wt}{\widehat}

\newcommand{\pos}[1]{\left(#1\right)_{+}}

\DeclareMathOperator{\li}{li}

\allowdisplaybreaks[1]
\title{Chen's theorem for every even integer under GRH}
\author{Yilin Liu}
\date{1 December 2026}
\begin{document}
\makeatletter
\begin{center}
{\LARGE\bfseries\parbox{.99\linewidth}{\centering\@title}\par}
\vspace{.8em}
{\large\@author\par}
\vspace{.4em}
{\small\@date\par}
\end{center}
\makeatother
\begin{abstract}
Assuming the generalized Riemann hypothesis for Dirichlet \(L\)-functions,
every even integer at least four is the sum of a prime and an integer
with at most two prime factors, counted with multiplicity. The second
summand is required to exceed one. The proof combines the published finite
verification of the binary Goldbach conjecture with a positive weighted
sieve valid throughout the remaining range. A compact smooth selector
allows both large prime factors in the switching term to be estimated
directly from GRH. Complete character orthogonality then treats every
actual sieve modulus by the same inequality. A probabilistic bound for
mixed Selberg denominators and positivity under conditioning give uniform
control of the direct count and of the prime divisors of the target.
The finite verification uses short interval computations; one monotone
estimate covers the infinite range. A reproducing program accompanies
the paper.
\end{abstract}

\section{Introduction}

Write \(\Om(m)\) for the number of prime factors of \(m\), counted with
multiplicity, and put
\[
 R_2(N)=\#\{p<N:p\text{ is prime},\ N-p\ge2,\ \Om(N-p)\le2\}.
\]
Chen's theorem asserts that \(R_2(N)>0\) for all sufficiently large even
\(N\)~\cite{Chen}. Explicit versions of the theorem have been developed
in~\cite{BJS,BS}. Under GRH, Bordignon and Starichkova obtained an explicit
doubly exponential threshold~\cite{BS}; a recent parameter refinement is
given in~\cite{Hubbard}. The result here covers the complete range.

\begin{theorem}\label{thm:main}
Assume GRH for every primitive Dirichlet \(L\)-function, including the
Riemann zeta function. Every even integer \(N\ge4\) satisfies
\(R_2(N)>0\). Moreover,
\[
 R_2(N)\ge \frac{N}{1000(\log N)^2}
 \qquad(N\ge4\cdot10^{18},\quad N\text{ even}).
\]
\end{theorem}

Thus the second summand can be prime, the product of two distinct primes,
or the square of a prime. The published computation of Oliveira e Silva,
Herzog and Pardi~\cite{OSP} supplies the range up to \(4\cdot10^{18}\).
Above that point we prove a positive weighted lower bound uniformly in
the target integer.

The proof has a common analytic structure throughout. A fractional
version of the usual switching selector leaves two genuinely smooth
large-prime factors. Their GRH estimates can be squared before a complete
character mean is taken over the actual sieve modulus. No partition by
primitive conductor or inducing cofactor is needed. Target-dependent
local factors are controlled by conditioning a nonnegative sieve
polynomial. For the direct count, a positive two-coordinate recurrence
uses exact character estimates together with a simple lower bound for a
mixed Selberg denominator. These ingredients lead to a small continuous
certificate and a separate monotone estimate on a half-line.

The numerical certificate establishes inequalities for intervals of
\(\log N\); it does not enumerate the remaining target integers. All
auxiliary bounds, parameter choices and interval endpoints are specified
in the ancillary files and checked by the program. The following sections
prove the switching identity, local conditioning and the analytic error
bounds.

\section{A smooth positive selector}\label{sec:selector}

Let \(N\) be an even target and set \(L=\log N\). All sums indexed by
\(p,q,r,s\) are over primes. For \(x>2\), define
\[
 V_x(N)=\prod_{\substack{2<p<x\\p\nmid N}}
       \left(1-\frac1{p-1}\right),\qquad
 V(x)=\prod_{2<p<x}\left(1-\frac1{p-1}\right).
\]
Use the reflected weights, extended by zero outside the unit interval,
\begin{equation}\label{eq:weights}
 W_A(t)=\frac35t^2(1-t),\qquad
 W_B(t)=\frac35t(1-t)^2=W_A(1-t).
\end{equation}
Both have integral \(M=1/20\) and supremum \(P=4/45\).
Choose \(2<z<y<Y\) with \(y^3>N\). For \(a,h>0\), put
\begin{equation}\label{eq:ramp}
 Y=ye^h,\qquad
 g_x(t)=\pos{1-(x/t)^a},\qquad
 v(t)=\frac{g_y(t)-e^{-ah}g_Y(t)}{1-e^{-ah}}.
\end{equation}
Then \(v\) increases from zero to one on \([y,Y]\). Its complement is a
positive average of sharp marks: if \(U\) has density
\(ae^{-au}/(1-e^{-ah})\) on \([0,h]\), then
\begin{equation}\label{eq:shared}
 v(t)=\PP(ye^U\le t),\qquad
 v(r)v(s)\le\min(v(r),v(s))=\PP(ye^U\le\min(r,s)).
\end{equation}

Let \(\Lambda_Y^N(b)\) equal \(\Lambda(b)\) when \(b\) is a power of a
prime exceeding \(Y\) and not dividing \(N\), and zero otherwise.
For a complement \(n=N-b\) that survives the active primes below \(z\),
define
\[
 \nu_v(n)=\sum_{q\ge z}(1-v(q))
             \bigl(\ind_{q\mid n}+\ind_{q^2\mid n}\bigr).
\]
The direct expression is
\begin{equation}\label{eq:direct-expression}
 \mathcal A_v=
 \sum_{b<N}\Lambda_Y^N(b)W_A(b/N)
 \ind_{(N-b,\,\prod_{2<p<z,\ p\nmid N}p)=1}
 \left(1-\frac{\nu_v(N-b)}2\right).
\end{equation}

Let \(\mathcal P_N\) be a nonnegative upper sieve on the source variable,
with all its sieve primes below \(y\). In particular
\(\mathcal P_N(p)\ge1\) for a prime \(p>Y\). Define
\begin{equation}\label{eq:switched}
 \mathcal B_v=\frac12
 \sum_{q\ge z}\sum_{r,s\ge y}
 W_B(qrs/N)v(r)v(s)\mathcal P_N(N-qrs),
\end{equation}
where \((r,s)\) is ordered. All marked primes \(q\) are included, whether
or not they divide~\(N\).

\begin{lemma}[Positive switching]\label{lem:selector}
With the preceding definitions,
\begin{equation}\label{eq:master}
 PLR_2(N)\ge
 \mathcal A_v-\frac L2\mathcal B_v
 -P\left(\frac{LN}{y-1}+L+(\log4)\sqrt N\right).
\end{equation}
\end{lemma}

\begin{proof}
A surviving source is a power of an odd prime not dividing \(N\), so
\((N-b,N)=1\). Its complement is therefore odd and \(z\)-rough.
If it has at least four
prime factors, at least two occurrences are below \(y\), since otherwise
three factors are at least \(y\) and their product exceeds~\(N\).
The two marks count two occurrences even when the same small prime is
repeated. Hence its direct coefficient is nonpositive.

A complement with three factors has at least one factor below \(y\).
Two small occurrences again give a nonpositive coefficient. In the
remaining case it is \(qrs\), with \(q<y\le r,s\), and
\[
 1-\frac{\nu_v(qrs)}2
 =\frac{v(r)+v(s)-1}{2}
 \le\frac{v(r)v(s)}2.
\]
The last inequality is \((1-v(r))(1-v(s))\ge0\), and holds also for
\(r=s\). The support implies \(q\le N/y^2<y\), so the small prime is
unique. For \(r\ne s\), the two orders in~\eqref{eq:switched}, together
with \(\log p\le L\), pay its residual direct weight. The diagonal costs
at most \(PL\sum_{j\ge y}N/j^2\le PLN/(y-1)\).

The unit complement costs at most \(PL\). Since \(Y^3>N\), the only
composite source powers that remain are squares. Their possible positive
contribution is at most \(P\theta(\sqrt N)\le P(\log4)\sqrt N\).
Every genuine prime source with a permitted complement contributes at
most \(PL\). This proves~\eqref{eq:master}.
\end{proof}

The product \(v(r)v(s)\) in this proof is essential. The shared random
threshold in~\eqref{eq:shared} will be used only for a positive ordinary
main term. For a signed character sum we retain the two smooth factors
separately.

\section{The direct sieve}\label{sec:direct}

We first record two estimates for the same filtered source. They provide
independent lower and upper bounds at each stage of a positive recurrence.

\subsection{Primitive character estimates}

For a primitive character \(\chi\) of conductor \(f\), write
\[
 U(\chi)=\sum_{b<N}\Lambda_Y^N(b)W_A(b/N)\chi(b).
\]
The Mellin transform of \(W_A\) is
\(\wt W_A(s)=(3/5)/((s+2)(s+3))\). Put
\[
 B=\sqrt{(5/2)(7/2)},\qquad s_0=\tfrac12+B.
\]
For a GRH zero \(\rho=1/2+i\gamma\),
\begin{equation}\label{eq:source-kernel}
 |\wt W_A(\rho)|\le\frac{3}{5B}
                         \Re\frac1{s_0-\rho}.
\end{equation}
This follows by squaring, since
\((\gamma^2+B^2)^2\le(\gamma^2+25/4)(\gamma^2+49/4)\).
The logarithmic derivative identity for the completed \(L\)-function
then gives constants \(c_1,c_0,c_P\) such that
\begin{equation}\label{eq:source-bound}
 |U(\chi)|\le\sqrt N(c_1\log f+c_0)\quad(\chi\ne1),\qquad
 |U(1)-MN|\le\sqrt N(c_0+c_P).
\end{equation}
The explicit constants are enclosed in Appendix~\ref{app:verification}.
Here and below conductor one denotes the zeta contribution.

For completeness, the conductor coefficient before rounding is
\(3/(10B)\). At a real \(s>1\), the needed logarithmic derivative is
bounded by
\[
 |L'/L(s,\chi)|\le
 2^{-s}\log2+2^{1-s}
 \left(\frac{\log2}{s-1}+\frac1{(s-1)^2}\right).
\]
The digamma inequality \(\psi(x)<\log x\) bounds the gamma factor.
For zeta, include its poles at zero and one and use
\(\zeta'/\zeta(s)<0\). Shift the weighted explicit formula to
\(\Re s=-1/2\); the functional equation gives a remainder bounded by
\(2(\log f+100)/\sqrt N\). The possible trivial residue at zero is
bounded separately. Deleting the first two powers of primes at most
\(Y\) costs at most
\[
 \frac{3\log4}{5N^2}(Y^3+Y^5).
\]
The remaining deleted powers cost at most
\[
 P\log4\left(N^{1/3}+\frac{L}{\log2}N^{1/4}\right),
\]
and primes dividing \(N\) cost at most \(PL^2/\log2\). The enclosed
zero constants have enough slack to pay these deletions, the shifted
line and the trivial residue uniformly. Their precise domain and
single combined allowance are recorded in the appendix. These estimates
prove~\eqref{eq:source-bound}.
The completed-function identity is used in the standard form
of~\cite{LLS}; the kernel estimate and all subsequent constants are
as above.

\subsection{A mixed Selberg denominator}

For a finite set \(H\) of odd primes, put
\[
 V_H=\prod_{p\in H}\frac{p-2}{p-1},\qquad
 G_H(R)=\sum_{d\le R}\mu(d)^2
                     \prod_{p\mid d}\frac{\nu(p)}{p-\nu(p)},
\]
where \(\nu(p)=2\) on \(H\) and \(\nu(p)=1\) otherwise.

\begin{lemma}\label{lem:selberg}
For \(R\ge1\), let the independent variables \(I_p\), \(p\in H\), have
Bernoulli means \(1/(p-1)\). Then
\begin{equation}\label{eq:selberg-jensen}
 V_HG_H(R)\ge
 \EE\pos{\log R-\sum_{p\in H}I_p\log p}
 \ge\log R-\sum_{p\in H}\frac{\log p}{p-1}.
\end{equation}
Also \(G_H(R)\ge\log R\).
\end{lemma}

\begin{proof}
At a prime in \(H\), use
\[
 \frac2{p-2}=\frac1{p-1}+\frac{p}{(p-1)(p-2)}.
\]
Expand the second term over \(e\mid\prod_{p\in H}p\). Grouping integers
by their radicals gives
\[
 \sum_{\substack{d\le X\\(d,e)=1}}\mu(d)^2
      \prod_{p\mid d}\frac1{p-1}
 \ge\sum_{\substack{n\le X\\(n,e)=1}}\frac1n.
\]
Write each integer as an \(e\)-smooth factor times an integer coprime
to \(e\). It follows that
\[
 \sum_{n\le X}\frac1n\le\frac e{\varphi(e)}
            \sum_{\substack{n\le X\\(n,e)=1}}\frac1n,
 \qquad
 \sum_{n\le X}\frac1n\ge\pos{\log X}.
\]
After multiplication by \(V_H\), the coefficient of each \(e\) is
exactly the probability of the corresponding Bernoulli subset. This
proves the first inequality. The second uses \(t_+\ge t\). The same
radical grouping without the distinguished subset proves the last claim.
\end{proof}

Let \(A_H(d)\) denote the source mass with \(d\mid N-b\), sieved by the
active members of \(H\), where \((d,N\prod H)=1\). Normalize by
\(MNV_H(N)/\varphi(d)\). Its absolute error from one is at most
\begin{equation}\label{eq:base-error}
 \frac{2^{|H|}d}{M\sqrt N}
 \left[c_1\left(\log d+\frac12\sum_{p\in H}\log p\right)+c_0\right]
 +\frac{c_P}{M\sqrt N}.
\end{equation}
Indeed a forced reduced class has total absolute character coefficient
one. At a hard prime the complement of one reduced class has principal
mass \((p-2)/(p-1)\) and the same total nonprincipal mass. The average
hard logarithmic conductor is at most half the sum of its prime
logarithms. Induction is exact because all inducing primes lie below
the source cutoff.

An independent upper bound is
\begin{equation}\label{eq:base-ls}
 \frac{L}{V_HG_H(R)}
 \left(1+\frac{P(R^2+1)d}{MN}\right),\qquad 1\le R<Y.
\end{equation}
Apply the integer large sieve~\cite{MV} on each superlevel interval of
\(W_A\) to the variable \((N-b)/d\). The forbidden classes number two
at active hard primes and one at the other primes. Removing a class at
a prime dividing \(d\) loses at most \(d/\varphi(d)\); merging the two
classes at a prime dividing \(N\) loses at most \(V_H(N)/V_H\). To see
this, write a local Selberg sum as \(G_0(R)+uG_0(R/p)\); reducing
\(u\) from \(a\) to \(b\le a\) changes it by a factor at most
\((1+a)/(1+b)\). The lengths of the superlevel intervals integrate to
\(MN/d\), while the constant error integrates to at most \(P(R^2+1)\).
The elementary upper bound \(PL/(MV_H)\) is available as well.

\subsection{One positive recurrence}

Store a lower deficit \(x\in[0,1]\) and an upper excess \(w\ge0\)
relative to the current principal product. Adding a sieve prime \(p\)
with \(g_p=1/(p-1)\) gives
\begin{equation}\label{eq:buchstab}
 (x,w)\longmapsto
 \left(\min\left(1,\frac{x+g_pw_p}{1-g_p}\right),
                  \frac{w+g_px_p}{1-g_p}\right),
\end{equation}
where the subscript denotes the forced modulus \(dp\). This is the
identity obtained by subtracting the forced \(p\)-branch, with opposite
ends of its enclosure. Every operation is positive and order preserving.
At every hard-prime stage, take the better of the recurrence and the
independent estimates~\eqref{eq:base-error}--\eqref{eq:base-ls}.
Only the two elementary bounds in Lemma~\ref{lem:selberg} are needed
for its denominator.

For a logarithmic modulus grid, let \(T_j\) shift by the prime's
upper logarithmic cell and interchange the two coordinates. If a prime
cell has \(\sum_p1/(p-2)\le m\), its combined action is at most
\begin{equation}\label{eq:positive-exp}
 e^m\exp(mT_j)
\end{equation}
on nonnegative nondecreasing vectors. This follows by comparing each
factor \((I+g_pT_j)/(1-g_p)\) with its exponential majorant. The shift
operators commute. A finite exponential series with an explicit positive
tail gives an integer-arithmetic implementation. Omitting a prime
dividing \(N\) can only improve both gaps.

The first-power marks are integrated with weight \(1-v(q)\), and the
square marks with the additional factor \(1/q\). The first weight is a
positive mixture of sharp cutoffs. Therefore the global prime-harmonic
discrepancy is paid once, using the largest upper step, rather than once
per cell. This yields a lower bound
\begin{equation}\label{eq:direct-alpha}
 \mathcal A_v-\mathcal E_{\rm elem}
 \ge MN V_z(N)
 \left(A+\frac12\sum_{\substack{z\le q<y\\q\mid N}}\frac1{q-1}\right),
\end{equation}
where \(\mathcal E_{\rm elem}\) denotes the three debits in
Lemma~\ref{lem:selector}. To obtain the refund, extend the positive upper
profile \(g_q(1+w_q)(1-v(q))\) to every marked prime, including
\(q\mid N\). At each such omitted mark below \(y\), one has \(v(q)=0\)
and \(w_q\ge0\). Its extended charge is at least \(g_q\), while its
actual charge is zero. Subtracting half these charges
proves~\eqref{eq:direct-alpha}.

\section{Positive upper sieves and local conditioning}\label{sec:upper}

We use upper polynomials \(\mathcal P(I)\) that are nonnegative on the
Boolean cube and at least one when all indicators are zero. A prime
dividing \(N\) is inactive: set its indicator to zero to obtain
\(\mathcal P_N\).

\begin{lemma}[Conditioning]\label{lem:conditioning}
Let independent Boolean coordinates have means \(g_p=1/(p-1)\), and
let \(P_0=\EE\mathcal P\). For every set \(E\) of coordinates,
\begin{equation}\label{eq:conditioning}
 \EE[\mathcal P\mid I_p=0\ (p\in E)]
 \le P_0\prod_{p\in E}(1-g_p)^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
Restrict the nonnegative expectation to the conditioning event
and divide by its probability.
\end{proof}

After the principal characters at all physical moduli have been combined
with their signs, their total contribution is
\[
 \mathcal B_{\rm pr}=\frac12\sum_{q\ge z}
  \EE[\mathcal P\mid I_p=0\ (p\mid Nq)]
  \sum_{r,s\ge y}W_B(qrs/N)v(r)v(s).
\]
Indeed the principal character of the two exterior prime variables
conditions precisely the coordinates dividing \(Nq\) to zero.
The extra factor for \(q\) is at most \(1+1/(z-2)\). There is no
coprimality restriction on the positive marked-prime sum.

Suppose its all-active principal charge, in units \(MNV_z(N)\), is \(C\).
The target primes below \(z\) cancel in this normalization. Put
\(S=\sum_{z\le p<y,\ p\mid N}g_p\) and
\(K=L/((z-2)\log z)\). Since there are at most \(L/\log z\) such
prime divisors,
\[
 \prod_{\substack{z\le p<y\\p\mid N}}(1-g_p)^{-1}-1
 \le \frac{e^K}{1-1/(z-1)}S.
\]
Consequently the refund in~\eqref{eq:direct-alpha} absorbs the entire
target-dependent excess whenever
\begin{equation}\label{eq:refund}
 C\frac{e^K}{1-1/(z-1)}\le\frac12.
\end{equation}
This is one scalar inequality for each interval, uniform in all its even
targets. All relevant sieve primes are below the hard mark threshold
\(y\), so the larger endpoint \(Y\) introduces no additional refund.

\subsection{Two elementary positive polynomials}

A useful finite polynomial is
\begin{equation}\label{eq:bonf}
 \prod_{p\in H}(1-I_p)
 \left(1-\sum_{p\in S}I_p+\sum_{p<r\in S}I_pI_r\right).
\end{equation}
If \(j\) of its soft indicators are one, the parenthesis is
\((j-1)(j-2)/2\). Thus it is nonnegative and equals one when \(j=0\).
Its principal mean and its absolute modulus moments are obtained from
one-dimensional sums over \(S\). For example the pair contribution to
\(\sum_m m^{-t}(\log m)^j\) is one half of the convolution of the
singleton moments, with the equal-prime diagonal removed.

For scalable levels we use the upper Rosser polynomial. For a descending
list of soft primes, the upper sieve tests the odd prefixes
\begin{equation}\label{eq:rosser-physical}
 \left(\prod_{i\le j}p_i\right)p_j^2<D.
\end{equation}
The lower sieve tests even prefixes. The first-failure expansion expresses
the upper excess, and the negative of the lower excess, as sums of
nonnegative terms. In particular every realized upper polynomial has
the positivity required by Lemma~\ref{lem:conditioning}.

We average the effective logarithms to obtain an exact continuum
comparison. Fix the outer endpoint \(Z\), omit the hard primes, and set
\[
 A(x)=\prod_{\substack{p<x\\p\ \mathrm{soft}}}(1-g_p)^{-1},\qquad
 t_p=\log Z\frac{A(p)}{A(Z)},\qquad
 t_{p+}=\frac{t_p}{1-g_p}.
\]
Choose independent \(X_p\in[t_p,t_{p+}]\) with density
\((t_p/g_p)x^{-2}\). Use the prefix tests
\(\sum_{i\le j}X_{p_i}+2X_{p_j}<u\). Their order is the prime order,
so each realization is a valid Rosser polynomial.

\begin{lemma}[Virtual Rosser comparison]\label{lem:virtual}
If \(X_p\ge(\log p)/\kappa\) and \(u=(\log D)/\kappa\), the averaged
coefficients have the Rosser physical support~\eqref{eq:rosser-physical},
absolute value at most one and their prescribed M\"obius sign. For
\(s=u/\log Z\ge2\) in the lower case and \(s\ge1\) in the upper case, their
principal means are bounded by the usual linear-sieve functions
\(V(Z)f(u/\log Z)\) from below and \(V(Z)F(u/\log Z)\) from above.
The products include the hard-prime factor. After coordinates are made
inactive, the corresponding actual product replaces \(V(Z)\).
\end{lemma}

\begin{proof}
The support statement follows from the lower bound on every \(X_p\)
and the last checked prefix. Write \(V_{s,N}(x)\) for the product over
active soft primes below \(x\), and \(V_s(x)\) for its all-active version.
The fixed hard product cancels before normalization. In the positive
first-failure expansion, a list ending at \(p_n\) has normalized weight
\(\prod_i g_{p_i}\,V_{s,N}(p_n)/V_{s,N}(Z)\). Enlarging to the full
fixed set of soft coordinates gives
\[
 \frac{V_{s,N}(p_n)}{V_{s,N}(Z)}
 \le\frac{V_s(p_n)}{V_s(Z)}=\frac{\log Z}{t_{p_n}}.
\]
For the first
\(n-1\) coordinates,
\[
 g_p\dd\mu_p=\frac{t_p}{x^2}\dd x\le\frac{\dd x}{x},
\]
while the last coordinate, including the product ratio, has measure
\(\log Z\dd x/x^2\). The ordered products of distinct prime cells
are disjoint. Enlarge their union to
\(0<x_n<\cdots<x_1<\log Z\), retaining the prefix inequalities.
For clarity, the first integral is \(f_1(s)=\max(0,3/s-1)\).
The later integrals satisfy
\[
 sf_n(s)=\int_{\ell_n(s)}^\infty f_{n-1}(v-1)\dd v,\qquad
 \ell_n(s)=
 \begin{cases}s,&n\text{ even},\\ \max(s,3),&n\text{ odd}.\end{cases}
\]
Their even sum is \(1-f(s)\), and their odd sum is \(F(s)-1\);
these are the positive Rosser recurrences
of~\cite[Section~2]{BJS}. Restoring the hard factor proves the assertion.
This argument uses the fixed outer endpoint only.
\end{proof}

For small levels the signed principal mean is evaluated directly.
Positive even prefixes are bounded above using lower cell endpoints;
negative odd prefixes are bounded below using upper endpoints.
Integration over positive quantile cells preserves these inequalities.
For large levels Lemma~\ref{lem:virtual} gives a short analytic bound.
These are two evaluations of the same averaged polynomial.

\section{One character estimate for every modulus}\label{sec:characters}

\subsection{A smoothed prime series}

Let \(1/2<\sigma<1\), \(d=\sigma-1/2\), and set
\[
 B=\sqrt{d(d+a)},\qquad s_0=\tfrac12+B>1,\qquad C=\frac a{2B}.
\]
For a primitive nonprincipal character of conductor \(f\), consider
\[
 G_\chi(s,x)=\sum_p\frac{\chi(p)}{p^s}g_x(p),\qquad s=\sigma+it.
\]
Under GRH it is analytic for \(\Re s>1/2\). One explicit bound is
\begin{equation}\label{eq:smooth-G}
 |G_\chi(\sigma+it,x)|\le
 \frac{x^{-d}}{\log x}
 \left\{C\log f+D(x)+C\log\left(1+\frac{|t|}{s_0+1}\right)\right\},
\end{equation}
where
\begin{align}\label{eq:smooth-D}
 D(x)&=C\left\{\log\frac{s_0+1}{2\pi}
              +\frac1{3s_0^2}+2U(s_0)\right\}+E(x),\\
 U(s_0)&=\frac1{s_0-1}+\frac{2(s_0-1)}{e s_0}.\nonumber
\end{align}
Here \(E(x)\) is the following positive prime-power and trivial-zero
allowance. With \(K=\lceil\log x/\log2\rceil\) and
\(\kappa_j\ge\sup_{t\ge x^{1/j}}\theta(t)/t\), take
\begin{align}\label{eq:prime-powers}
 E(x)={}&\sum_{j=2}^K
  \kappa_j\frac{j\sigma}{j\sigma-1}x^{1/j-1/2}\nonumber\\
 &+x^{-1/2}\left\{
 \frac{\log2}{1-2^{-\sigma}}\left(1+\frac2{K\sigma-1}\right)
 +\frac a{\sigma(\sigma+a)}+\frac12\log\left(1+\frac a\sigma\right)
 \right\}.
\end{align}
The elementary choice \(\kappa_j=\log4\) always suffices. Schoenfeld's
RH estimate~\cite{Schoenfeld} gives the sharper choice
\(\kappa_j=1+\epsilon(\log x/j)\) in its range, where
\(\epsilon(u)=u^2e^{-u/2}/(8\pi)\).

\begin{proof}[Proof of \eqref{eq:smooth-G}]
First take \(\Re s>1\) and apply Mellin inversion to the
\(\Lambda\)-weighted series. The kernel at a zero \(\rho\) is
\[
 x^{\rho-s}\frac a{(s-\rho)(s+a-\rho)}.
\]
Shift the line to the left. The nontrivial zero series is absolutely
convergent on compact subsets of \(\Re s>1/2\). If
\(u=t-\Im\rho\), its kernel satisfies
\[
 \frac a{\sqrt{(d^2+u^2)((d+a)^2+u^2)}}
 \le\frac aB\frac B{B^2+u^2}.
\]
Use the logarithmic derivative of the completed function at \(s_0+it\).
The gamma factor is bounded by
\(\Re\psi(z)\le\log|z|+1/(12(\Re z)^2)\). This follows from the
Laplace formula for the digamma function and
\(0<\tfrac12\coth(u/2)-1/u\le u/12\).
Also \(|L'/L(s_0+it)|\le-\zeta'/\zeta(s_0)\le U(s_0)\): compare the
positive unimodal sum \(\sum_{n\ge2}(\log n)n^{-s_0}\) with its integral
and twice its maximum, and use \(\zeta(s_0)\ge1/(s_0-1)\).

Integrate in the real part from \(\sigma\) to infinity. The zero
majorant can be kept fixed and \(\int_0^\infty x^{-u}\dd u=1/\log x\).
This replaces \(\Lambda(n)\) by \(\Lambda(n)/\log n\). Remove prime
powers by partial summation using \(\theta(t)\le\kappa_jt\); the
\(j\)-th power contributes the \(j\)-th summand
of~\eqref{eq:prime-powers}. Beyond \(K\), sum the geometric bound
\(\sum_{n\ge2}n^{-j\sigma}
 \le2^{-j\sigma}(1+2/(j\sigma-1))\).
Trivial zeros have spacing two; their decreasing kernel sum is at most
its first term and half its integral, giving the last two terms of
\eqref{eq:prime-powers}. Analytic continuation proves the asserted
formula on the required half-plane.
\end{proof}

Two optional sharpenings involve only positive sums. An Euler sum through
\(X\), with a uniform upper bound \(\theta(t)\le\kappa_Xt\) for
\(t\ge X\), replaces \(U(s_0)\) by the smaller of itself and
\begin{equation}\label{eq:euler-head}
 \sum_{p\le X}\frac{\log p}{p^{s_0}-1}
 +\frac{\kappa_Xs_0X^{1-s_0}/(s_0-1)-\theta(X)X^{-s_0}}
        {1-X^{-s_0}}.
\end{equation}
Partial summation proves the tail. Where the RH bound applies, the
coefficient of \(x^{1/j-1/2}\) in~\eqref{eq:prime-powers} can instead be
bounded by
\[
 \frac{ja}{(j\sigma-1)(j\sigma+ja-1)}
 +\epsilon(\log x/j)
 \left(\frac{j\sigma}{j\sigma-1}
       +\frac{j\sigma+ja}{j\sigma+ja-1}\right).
\]
To obtain this expression retain the smoothing factor in the prime-power
sum. The main integral is a difference of two power integrals. Bound the
variation of the two decreasing terms separately in the error integral.

Combining the two cutoffs in~\eqref{eq:ramp}, with absolute values taken
separately, gives
\begin{equation}\label{eq:ramp-G}
 \left|\sum_p\chi(p)p^{-\sigma-it}v(p)\right|
 \le y^{-d}\{A_r+B_r(\log f+\ell(t))\}=:\mathcal G_f(t),
 \qquad \ell(t)=\log(1+|t|/2).
\end{equation}
The coefficients \(A_r,B_r\) are the corresponding positive linear
combinations from~\eqref{eq:smooth-G}, divided by \(1-e^{-ah}\).
They are explicit and independent of the particular character.

\subsection{A complete character mean}

\begin{lemma}\label{lem:orthogonality}
For an odd modulus \(m\) and coefficients supported on odd primes in
\([A,B]\),
\begin{equation}\label{eq:qmean}
 \frac1{\varphi(m)}\sum_{\chi\bmod m}
       \left|\sum_{A\le q\le B}c_q\chi(q)\right|^2
 \le\left(1+\left\lfloor\frac{B-A}{2m}\right\rfloor\right)
                      \sum_{A\le q\le B}|c_q|^2.
\end{equation}
The assertion allows arbitrary deletions and multipliers of modulus
at most one in the coefficients.
\end{lemma}

\begin{proof}
Orthogonality groups the left side by reduced residue classes. Odd
integers in any such class have spacing \(2m\). Apply Cauchy's
inequality in each class.
\end{proof}

All the hard primes used here are below \(z\). Fix a hard-character
twist \(\xi\), and a physical soft modulus \(m\)
in the upper polynomial. Retain the finite marked-prime sum
\(Q_\chi(t)\) on \([z,N/y^2]\), with all unit restrictions from
induction. If \(\xi\chi\) is nonprincipal, its primitive conductor is
at most \(hm\), where \(h\) is the conductor of \(\xi\). The large
primes exceed every sieve prime, so induction on their two series is
exact. Therefore
\begin{equation}\label{eq:one-modulus}
 \frac1{\varphi(m)}
 \sum_{\substack{\chi\bmod m\\\operatorname{cond}(\xi\chi)>1}}
       |Q_\chi(t)|\,|R_{\xi\chi}(t)|^2
 \le\mathcal G_{hm}(t)^2
 \left(\frac1{\varphi(m)}\sum_{\chi\bmod m}|Q_\chi(t)|^2\right)^{1/2}.
\end{equation}
Only the nonprincipal subset uses the GRH bound. The quadratic mean may
include every character because it is nonnegative. This also treats
\(m=1\). At each physical modulus, the character product of primitive
conductor one belongs to the ordinary mass. When \(h=m=1\), the entire
nonprincipal group is empty.

On positive prime blocks, Lemma~\ref{lem:orthogonality} supplies an upper
bound \(\mathcal Q_m\) for the last factor. Minkowski's inequality
allows the block norms to be added. Since \(\sqrt{1+x}\le1+\sqrt x\),
one may also bound
\begin{equation}\label{eq:q-two-moments}
 \mathcal Q_m\le Q_0+Q_1m^{-1/2}.
\end{equation}
The numbers \(Q_0,Q_1\) depend only on positive prime-power sums in the
blocks. They introduce no individual residue-class data.

For a hard set \(H\), each possible hard primitive-conductor group has
absolute Fourier mass \(V_H\). If a hard coordinate is inactive, the
same bound dominates: its two groups have total multiplier
\(2(p-2)/(p-1)\ge1\), and the conductor majorant is increasing.
Writing \(\lambda_m\) for the physical soft coefficient, we obtain the
single error bound
\begin{equation}\label{eq:uniform-switch-error}
 |\mathcal B_v-\mathcal B_{\rm pr}|
 \le\frac{V_HN^\sigma}{4\pi}
 \sum_m|\lambda_m|\sum_{h\mid\prod H}
 \int_{\Reals}|\wt W_B(\sigma+it)|
               \mathcal Q_m\mathcal G_{hm}(t)^2\dd t.
\end{equation}
The summand \(h=m=1\) may be omitted. The factor \(1/2\) in the
definition of \(\mathcal B_v\) is included here.

The Mellin transform
\[
 \wt W_B(s)=\frac{6/5}{(s+1)(s+2)(s+3)}
\]
has cubic decay. Its moments against \(1,\ell,\ell^2\) converge
absolutely and are bounded by interval quadrature and an explicit
integral tail. Mellin inversion begins on \(\Re s>1\); the analytic
continuation in~\eqref{eq:smooth-G} and logarithmic vertical growth
justify shifting to \(\sigma\). The marked sum stays finite throughout.

The relaxed form~\eqref{eq:q-two-moments} reduces the quadratic
polynomial~\eqref{eq:bonf} to the six
moments \(\sum_m|\lambda_m|m^{-t}(\log m)^j\), with
\(t\in\{0,1/2\}\) and \(0\le j\le2\). The finite certificate retains
the slightly sharper integer part in~\eqref{eq:qmean}, summing the
same bound over the small set of actual moduli. For the averaged Rosser
polynomial, a positive count of its physical support supplies the same
bound. In both cases~\eqref{eq:uniform-switch-error} is the complete
nonprincipal estimate.

\section{The ordinary switched mass}\label{sec:ordinary}

Only a positive ordinary mass remains. The shared-threshold inequality
in~\eqref{eq:shared} reduces it to an average of sharp exterior cutoffs
\(T=ye^u\). Each cutoff can be bounded by a positive transport of
prime-counting measure to logarithmic-integral measure.

Suppose an interval of primes admits nonnegative transport distances
\(\delta_-,\delta_+\) such that the inverse-\(\li\) image of
\((\pi(p)-1,\pi(p)]\) lies in
\([pe^{-\delta_-},pe^{\delta_+}]\). These intervals are disjoint and
have \(\dd x/\log x\)-mass one. Consequently, replacing both exterior
primes by real variables uses the lower cutoff
\(T_0=Te^{-\delta_-}\) and the positive envelope
\begin{equation}\label{eq:weight-envelope}
 \overline W(v)=
 \max_{e^{-2\delta_+}\le t/v\le e^{2\delta_-}}W_B(t).
\end{equation}
No sign cancellation is used in this replacement.

Schoenfeld's RH bound for \(|\pi(x)-\li(x)|\) supplies equal distances
\(\delta_- =\delta_+\)~\cite{Schoenfeld}. To verify a distance it
suffices to check
\[
 \frac{\delta p e^{-\delta}}{\log p+\delta}
    > E(p)+1,
\]
where \(E\) bounds the counting error; the left side bounds the
logarithmic-integral mass traversed in either direction. The needed
ratios decrease beyond the lower cutoff, so one endpoint suffices.
In the finite range, B\"uthe~\cite[Theorem~2]{Buthe} gives
\(0<\li(x)-\pi(x)\le E_B(x)\), where
\[
 E_B(x)=\frac{\sqrt x}{\log x}
       \left(1.95+\frac{3.9}{\log x}+\frac{19.5}{\log^2x}\right).
\]
Here \(\delta_+=0\) is admissible. The verifier checks that every
exterior prime lies in the published range before using this estimate.

Write \(\mathcal B_{\rm ord}(T)=
\frac12\sum_{q\ge z,\ r,s\ge T}W_B(qrs/N)\).

For \(u=\log q/L\), \(w=1+\log v/L\) and
\(e=\log T_0/L\), define
\begin{equation}\label{eq:ordinary-kernel}
 J_e(u,w)=
 \begin{cases}
 \displaystyle\frac1{w-u}\log\frac{w-u-e}{e},&w-u>2e,\\[4pt]
 0,&w-u\le2e.
 \end{cases}
\end{equation}
Integrating the two real exterior variables gives, with the ordered half
already included,
\begin{equation}\label{eq:ordinary-bound}
 \frac L{MN}\mathcal B_{\rm ord}(T)
 \le\frac1M\sum_{q\ge z}\frac1q
       \int_0^{e^{2\delta_+}}\overline W(v)
                  J_e\left(\frac{\log q}{L},1+\frac{\log v}{L}\right)
                  \dd v.
\end{equation}
Indeed the substitution \(s=Nv/(qr)\) leaves the integral
\[
 \frac12\int_{\log T_0}^{A-\log T_0}
       \frac{\dd t}{t(A-t)}
 =\frac1A\log\frac{A-\log T_0}{\log T_0},
 \qquad A=\log(Nv/q).
\]

The kernel in~\eqref{eq:ordinary-kernel} increases in \(w-u\) in the
parameter range used. Its ratio \((w-u-e)/e\) stays below two, which
proves this by differentiation. Thus endpoint rectangles have a fixed
upper direction. The integral of \(\overline W\) is explicit: its
three pieces are a scaled increasing cubic, a constant peak, and a
scaled decreasing cubic. The unsmoothed normalized antiderivative is
\(6t^2-8t^3+3t^4\).

The small marked primes are summed directly. Include their local
conditioning premium by replacing \(1/q\) by
\((q-1)/(q(q-2))\). Beyond a fixed prime prefix, partial summation and
the explicit prime-harmonic estimates of~\cite[Lemma~16]{BJS}
and~\cite[Lemma~3.2]{JS} apply. A useful uniform discrepancy is
\begin{equation}\label{eq:harmonic}
 \Delta(t)=\frac{2e^{-t/2}+9.8\cdot10^{-6}}t+e^{-t}.
\end{equation}
It includes a possible endpoint atom. A decreasing positive test costs
at most its maximum times this discrepancy. The same principle bounds
the marked-prime energies in~\eqref{eq:qmean}. For the direct recurrence,
the replacements of \(1/p\) by \(1/(p-1)\) or \(1/(p-2)\) have an
additional elementary convergent tail.

There is also a useful direct partial-summation enclosure. Here take
\(e=\log T/L\), without a transport shift, and put
\[
 H_q=\log\frac{1-2e}{\beta}+\Delta(\beta L),\qquad
 H_r=\log\frac{1-\beta-e}{e}+\Delta(eL).
\]
Relative to the real integral with kernel \(J_e\), replacing the three
prime measures incurs at most
\begin{equation}\label{eq:ordinary-discrepancy}
 \Delta(\beta L)J_e(\beta,1)
 +\frac{H_q}{2e}\Delta(eL)
 +\frac{\epsilon(eL)(3P+M/(eL))H_qH_r}{2Me}.
\end{equation}
For fixed \(q,r\), write \(U=N/(qr)\) and integrate
\(W_B(s/U)/\log s\) against \(\dd(\theta(s)-s)\).
The lower boundary and \(\int_0^1v|W_B'(v)|\dd v\) contribute at most
\(3P\); the derivative of the reciprocal logarithm contributes
\(M/(eL)\). The remaining reciprocal-prime test is increasing and at
most \(1/e\), and the \(q\)-kernel is decreasing. Layer cake gives
the first two terms. Retaining an exact initial \(q\)-sum replaces
the first discrepancy by its value at the start of the remaining tail.
Thus either this enclosure or~\eqref{eq:ordinary-bound} can be used.

Average the chosen enclosure over the positive law of the threshold
in~\eqref{eq:shared}, and include the marked-prime premium. If the
result is \(m_0\), the all-active principal charge is
\begin{equation}\label{eq:principal-charge}
 C=\frac{P_0m_0}{2V(z)}.
\end{equation}
The outer factor \(1/2\) here is the external switching factor
\(L/2\). The ordered half was already included
in~\eqref{eq:ordinary-bound}. Lemma~\ref{lem:conditioning} and
\eqref{eq:refund} make this one charge uniform in the target.

On the infinite range, one can bound the radial endpoint by one and
drop the two ramp factors. For \(z=N^\beta\), \(y=N^\eta\), the
ordinary main integral then reduces to
\begin{equation}\label{eq:ordinary-ray}
 I(\beta,\eta)=\int_\beta^{1-2\eta}
       \frac1{u(1-u)}\log\frac{1-u-\eta}{\eta}\dd u.
\end{equation}
Partial summation bounds the three replacement errors by fixed multiples
of \(\Delta(\beta L)\), \(\Delta(\eta L)\) and
\(\epsilon(\eta L)\). All are decreasing at the starting point of the
ray. This supplies an analytic upper envelope for the same ordinary
mass without further subdivisions in~\(L\).

\section{A continuous positivity certificate}\label{sec:certificate}

The numerical task now has one form. Let \(A\) be the direct lower
coefficient in~\eqref{eq:direct-alpha}, let \(C\) be the ordinary charge
in~\eqref{eq:principal-charge}, and let \(E\) be the right side
of~\eqref{eq:uniform-switch-error} multiplied by
\(L/(2MNV(z))\). It is sufficient to prove
\begin{equation}\label{eq:positivity}
 A-C-E\ge\varepsilon>0.
\end{equation}
The replacement of \(V_z(N)\) by \(V(z)\) in the error is in the
upper direction. The principal term uses~\eqref{eq:refund}, or a direct
upper bound for the entire target factor.

\begin{proposition}\label{prop:certificate}
For every even \(N\ge4\cdot10^{18}\), the common weights and cutoff
rules in Appendix~\ref{app:verification} satisfy~\eqref{eq:positivity}
with \(\varepsilon=10^{-3}\).
\end{proposition}

\begin{proof}
On the compact range, the direct recurrence, the nonnegative upper
polynomial and the character estimate are evaluated on closed enclosures
of the target logarithm. All entries are bounded in the adverse
direction over the entire enclosure. The integer and interval
arithmetic procedures, their continuous-coverage checks, and the
resulting margins are specified in the appendix.

For the infinite range, keep the same selector and upper polynomial,
and use a virtual lower Rosser sieve on the direct expression. Its
principal coefficient is bounded below by
\begin{equation}\label{eq:ray-direct-main}
 f\left(\frac{\alpha}{\kappa\beta}\right)
 -\frac12\EE\int_\beta^{\eta+U/L}
     F\left(\frac{\alpha/\kappa-u}{\beta}\right)\frac{\dd u}{u},
\end{equation}
up to the decreasing prime-harmonic discrepancy. The direct level is
\(N^\alpha\). For a mark at \(u=\log q/L\), the available virtual level
is \((\alpha-u)L/\kappa\ge(\alpha/\kappa-u)L\); the decrease of \(F\)
therefore gives the displayed upper charge. The expectation uses the
same law of \(U\) as the ramp;
it can be bounded by the integral up to \(\eta\) and the largest tail
integrand multiplied by \(\EE U/L\). Both \(f\) and the marked integral
are explicit one-dimensional integrals in the range used.

The square marks do not require additional Rosser moduli. Their
absolute cost is at most \(PLN/(2(z-1))\); the ordered diagonal costs
at most \(PLN/(y-1)\). Since \(y\ge2z-1\), their sum is at most
\(PLN/(z-1)\). Add the unit and false-source debits of
Lemma~\ref{lem:selector}. Thus all marked moduli in the following
count carry only one first-power mark.

Here is a uniform bound for all the remaining character coefficients.
Take the fixed hard product \(H_0\). For the upper and lower Rosser
supports, the last checked prefix, with at most one smaller prime
appended, gives a physical modulus bound \(m\le\rho D\), for a fixed
\(\rho<1\). The singleton lower list and the empty marked list satisfy
the same bound at the selected starting point. An unmarked modulus
has no prime factor at least \(z\); a marked modulus has exactly one,
which recovers its mark uniquely. Their supports are therefore
disjoint. Writing \(\delta=\varphi(2H_0)/(2H_0)\), direct counting in
one period gives
\begin{equation}\label{eq:coarse-support}
 \#\{m\le X:(m,2H_0)=1\}\le\delta X+2,\qquad
 \sum_{\substack{m\le X\\(m,2H_0)=1}}\frac1{\sqrt m}
 \le2\delta\sqrt X+2.
\end{equation}

The direct character error is consequently a fixed linear combination
of \(L e^{(\alpha-1/2)L}\), \(L^2e^{(\alpha-1/2)L}\) and more rapidly
decreasing terms. In~\eqref{eq:uniform-switch-error}, use
\[
 \mathcal Q_m\le z^{1/2-\sigma}\sqrt{H_q}
       \left(1+\sqrt{\frac{N}{2my^2}}\right),\qquad
 H_q=\log\frac{1-2\eta}{\beta}+\Delta(\beta L_0),
\]
where \(L_0\) is the starting point of the half-line.
The two counts in~\eqref{eq:coarse-support} give an analogous finite
sum of \(L^2e^{-cL}\) with \(c>0\). The smooth prime-series coefficients
are bounded at the starting point of the half-line. The ordinary
term uses~\eqref{eq:ordinary-ray}, its decreasing replacement errors,
and the virtual upper function \(F\).

Every subtracted allowance is nonincreasing, or uniformly bounded by
its left-endpoint majorant; the unmarked value of \(f\) is constant.
In particular,
\(L^j e^{-cL}\) decreases for \(L\ge j/c\), and the other
discrepancies decrease directly. Thus one interval evaluation of three
one-dimensional integrals proves~\eqref{eq:positivity} on the whole
half-line. The full scalar expressions and their endpoint enclosures
appear in the verifier. Their common margin exceeds the value asserted
in the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The published binary Goldbach verification~\cite{OSP} proves existence
through \(4\cdot10^{18}\). Proposition~\ref{prop:certificate} and
Lemma~\ref{lem:selector} give, at and above that point,
\[
 PLR_2(N)\ge10^{-3}MN V_z(N).
\]
The product estimate in the appendix gives
\(V_z(N)\ge V(z)\ge0.58/(\beta L)\).
With the fixed values of \(\beta,M,P\), this implies the stated
quantitative bound.
\end{proof}

\clearpage
\appendix
\section{Verification}\label{app:verification}

\subsection{Common parameters and scope}

All decimal constants in the program denote exact rationals before
elementary functions are enclosed. The selector and Mellin parameters
throughout the analytic proof are
\[
 (\beta,\eta,a,h,\sigma,\kappa)
 =\left(\frac9{100},\frac{167}{500},5,\frac25,\frac23,
              \frac{5001}{5000}\right).
\]
In particular \(z=N^\beta\), \(y=N^\eta\), \(Y=ye^h\), and \(y^3>N\).
The compact beginning uses~\eqref{eq:bonf} with hard primes
\(\{3,5,7,11\}\) and soft primes below \(N^{23/200}\). The continuation
uses the averaged upper Rosser polynomial with hard primes
\(\{3,5,11\}\) and fixed outer endpoint \(y\). For each numerical
interval \([L_0,L_1]\subset[50,92]\), its physical level is fixed at
\(D_B=\exp(11L_0/25-4)\). Thereafter the level is
\(D_B=e^{-4}N^{11/25}\).
Every sieve prime is below \(y\). The lower Rosser level on the infinite
range is \(D_A=N^{49/100}\).

There are 20 intervals in the first range and 209 in the continuation.
They cover the full compact range continuously. For the infinite
range, \(H_0=165\), \(\delta=8/33\), and \(\rho=17/361\) in
\eqref{eq:coarse-support}. If \(t\) is the last checked soft prime,
the physical modulus is at most \(D/t^2\), or \(Dp/t^2\) with the
next soft prime \(p<t\). For \(t=7,13,17,19\), the largest ratios
are \(1/49,7/169,13/289,17/361\); for \(t\ge23\) the ratio is
less than \(1/23\). The exceptional empty and singleton lists
are checked separately by the program.

The following margins all use the same unit \(MNV_z(N)\). They are
deliberately rounded down; the program reports the more precise values.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Range of \(L=\log N\) & Verification & Lower margin\\
\midrule
\([\log(4\cdot10^{18}),50]\) & Positive quadratic upper sieve & \(>0.004\)\\
\([50,1500]\) & Averaged Rosser upper sieve & \(>0.001\)\\
\([1500,\infty)\) & One monotone envelope & \(>0.01\)\\
\bottomrule
\end{tabular}
\end{center}
The source constants in~\eqref{eq:source-bound} are
\[
 (c_1,c_0,c_P)=(0.101419,0,0.082).
\]
Their pre-deletion intercepts are less than \(-0.005490\) and
\(0.080613\). For \(L\ge42.83\), \(Y\le N^{0.45}\), the filtration,
shifted line and trivial residue together cost less than
\(0.000333\sqrt N\). On the compact range, every character used in a
nontrivial direct base has \(\log f\le2000\). On the ray use
\(\log f\le\log165+0.49L\); the same normalized errors decrease there.
The program rederives these enclosures from the formulas in
Section~\ref{sec:direct}.

\subsection{Prime products and moving intervals}

The program checks
\[
 V(x)\log x\ge0.58\ (x\ge41),\qquad
 V(x)\log x\ge0.738\ (x\ge10^4).
\]
For the first estimate multiply the finite product below 41, then use
\(\Delta(\log41)+2/(41-3)\) for the logarithm of the tail correction.
The second is the same calculation at \(10^4\).

The virtual-support comparison is verified at the finite anchor
\(T=1090697\). Between consecutive primes, \((\log x)V(x)\) increases,
so only the values immediately before primes need to be tested. The
program checks that all such endpoints from 13 to \(T\) are bounded
by the endpoint at \(T\). Below 13 it includes the adjustments for
omitting 3 and 11. For \(T\le u<Z\),
\[
 \log\left\{\frac{V_s(u)}{V_s(Z)}
                    \frac{\log u}{\log Z}\right\}
 \le\Delta(\log T)+\frac2{T-3}<\log\kappa .
\]
Indeed
\(-\log(1-1/(p-1))\le1/p+2/((p-1)(p-2))\);
the nonlinear part is bounded by its telescoping integer sum.
Joining at \(T\) proves \(X_p\ge\log p/\kappa\) for every required
outer endpoint. The additional hard prime 5 can only improve the
product ratio.

In the first range the actual prime sets change at the natural cells
\[
 \frac{\log p}{\beta}<L\le\frac{\log p'}{\beta},
\]
where \(p,p'\) are successive primes. On that cell the fixed integer
representative \(z_*=p+1\) gives exactly the same sieve and marked-prime
sets as \(z=N^\beta\). Each true cell is covered by outward-rounded
numerical intervals carrying that representative. At the upper boundary
the left cell applies. The verifier checks the coverage of each true
cell, including its endpoints, before joining the cells.
Thus rounding an enclosure across a boundary makes no assertion that
the two sieve products are equal beyond their assigned true cell.

The prime-counting transport uses B\"uthe's bound only when
\(p\le N/(z_*T)<10^{19}\) on the original triple support.
Take \(z_*=z\) when no integer representative is used.
For \(b=\inf\log T\), the one-sided distance used is
\[
 \delta_-=1.01\left[
 \left(1.95+\frac{3.9}b+\frac{19.5}{b^2}\right)e^{-b/2}
 +be^{-b}\right],\qquad\delta_+=0.
\]
Both terms decrease for \(b>10\), and
\(1.01e^{-\delta_-}>1\). Hence the mass between \(pe^{-\delta_-}\)
and \(p\) exceeds the counting error plus one. Only after this
transport is the real integral enlarged.

\subsection{Ordinary mass on a whole interval}

For a threshold offset \(t\ge0\) and a target interval \([L_0,L_1]\),
put \(e=\eta+t/L_1\), \(Z=\beta L_0\), \(E=eL_0\),
\(C_*=250000\), and \(u_*=\max(\beta,\log C_*/L_1)\).
In~\eqref{eq:ordinary-discrepancy} evaluate \(H_q,H_r\) and the
discrepancies at these lower endpoints. A principal mass enclosure,
before the marked-prime premium, is
\begin{align*}
 &\frac1M\int_0^1 W_B(v)
 \left\{\sum_{e^Z\le p<C_*}\frac{J_e(\log p/L_1,w)}p
       +\int_{u_*}^{1-2e}J_e(u,w)\frac{\dd u}u\right\}\dd v\\
 &\quad+\Delta(\max(Z,\log C_*))J_e(u_*,1)
       +\frac{H_q}{2e}\Delta(E)
       +\frac{\epsilon(E)(3P+M/E)H_qH_r}{2Me},
       \qquad w=1+\frac{\log v}{L_1}.
\end{align*}
An integral with an empty support is zero. The true threshold is at
least \(N^e\), and increasing \(w\), decreasing \(\log p/L\), or
enlarging the initial prime sum increases the mass. Radial cells use
the exact antiderivative given in Section~\ref{sec:ordinary};
logarithmic tail cells use their exact \(\dd u/u\) mass. Multiply by
at most \(1+1/(e^Z-2)\) for the marked-prime premium.

The exact prime prefix and the lower prime-harmonic bound imply
\[
 V(y)\log y\le V(C_*)\log C_*
 \exp\left\{\frac{2}{\sqrt{C_*}\log C_*}
       +\frac{0.000006836}{\log C_*}
       +\frac{0.000002964}{\eta L_0}\right\}.
\]
The denominator \(V(z)\) is bounded below at an integer strictly above
\(e^{\beta L_1}\). Beyond the prefix the uniform harmonic product bound
is used. The upper Rosser polynomial keeps its fixed outer endpoint
\(y\) throughout the threshold average. When the implementation uses
\(eL_0\) instead of \(\eta L_0\) in the last anchor error, its extra
factor of at least \(1.00001\) dominates the whole change, since
\(\exp(0.000002964/(\eta L_0))<1.00001\).

\subsection{Interval evaluation}

The compact direct certificate implements~\eqref{eq:buchstab} with
integer gaps and an outward exponential tail
in~\eqref{eq:positive-exp}. Its only Selberg denominators are the two
bounds in Lemma~\ref{lem:selberg}. For wide intervals, the modulus
coordinate is relative: \(\log d/L\le u\). If
\[
 r_0=\min\left(\eta L_0-\log2,\,
                  \frac{(1-u)L_0-\log L_0}{2}\right),
\]
then, for the chosen radius and \(J_H=\sum_{p\in H}\log p/(p-1)\),
\[
 \frac{V_HG_H(R)}{L}\ge
 \frac{\max(V_Hr_0,r_0-J_H)}{L_0}.
\]
This follows because \((\log L)/L\) decreases. The numerator in the
large-sieve error is bounded at \(L_0\) as well.
At every intermediate cutoff \(N^v\), the upper cap can use
\(J_H\le vL\). The latter bound follows by summing odd primes through
a finite anchor and applying partial summation with
\(|\theta(t)-t|\le\sqrt t\log^2t/(8\pi)\) to the tail.

An increasing upper mark profile is a sum of positive jumps. Each
jump at \(u\) multiplies a reciprocal-prime interval
\([N^u,N^\eta e^U)\). Through the finite prime prefix, its discrepancy
is bounded at the prime endpoints of the moving interval; beyond the
prefix use~\eqref{eq:harmonic}. Summing the positive jumps, and then
averaging over \(U\), proves the implemented mark enclosure. This
retains the dependence of both endpoints on \(L\).

The same nondecreasing profile can instead be evaluated at
\(\log p/L_0\). Sum \(1/(p-1)\) through the prime prefix, starting
at \(e^{\beta L_0}\) and using the ramp base \(e^{\eta L_1}\).
Above the prefix, integrate against \(\dd t/t\) and add
\[
 \left\{\Delta(a_0)+\frac1{e^{a_0}-1}\right\}\sup H,
 \qquad a_0=\max(\beta L_0,\log250000),
\]
where \(H\) is the upper mark profile. The second term is the
telescoping integer bound for \(1/(p(p-1))\). Prove this for each
sharp cutoff and then average positively. The program uses the smaller
of these two scalar bounds for the same recurrence.

For the Rosser support count, round each \(\log p\) down to a fixed
positive grid. Process the prime cells in decreasing order. A state
records its total rounded logarithm and the parity of the number of
chosen primes. Selecting \(k\) primes from a cell of cardinality at
most \(n\) has weight at most \(\binom nk\). Check the last required
odd prefix within that cell; all earlier ones there are weaker. Every
operation in this two-parity recurrence is nonnegative. Rounded-down
logs enlarge the admissible support. If the grid width is \(d_0\),
the true total logarithm is at most
\(\log7/(\log7-d_0)\) times the rounded total.
These facts give directed modulus buckets for
\eqref{eq:uniform-switch-error}. At large levels the two elementary
counts~\eqref{eq:coarse-support} replace the bucket calculation.

The ordinary mean of the averaged polynomial is enclosed by positive
quantile cells: lower effective logarithms bound the even terms above;
upper logarithms bound the odd terms below. Small exact rational
enumerations independently check this recursion. The prime-cell
counter and its two-parity recurrence are also compared with direct
enumeration on small supports.

\clearpage
\subsection{Reproduction}

Run
\[
 \texttt{python3 anc/verify.py}
\]
from the extracted source directory. The program checks the common
analytic constants, regenerates the finite and middle interval bounds,
checks their continuous coverage, and verifies the infinite envelope.
It reconstructs the primes and support bounds that it uses. The
published binary Goldbach computation is an external input.

The implementation requires Python, NumPy, and mpmath. The signed principal
evaluator uses Python integers for fixed-point arithmetic.

The ancillary files contain the numerical specification and the
implementation, together with the recorded output of a complete run of the earlier C++ implementation.
Integer recurrences round upward, Decimal elementary functions have
explicit guards, array operations round outward, and the scalar
half-line integrals use interval arithmetic. The positivity assertions
are applied to lower endpoints after both upper charges have been
subtracted. The program is a numerical verifier of the stated
inequalities; the analytic implications are the lemmas in this paper.

\section*{Acknowledgment}
The author used OpenAI's GPT-6.2 Astra to develop and review the proofs.


\begin{thebibliography}{99}\small\raggedright\setlength{\itemsep}{1pt}
\bibitem{Chen} J. R. Chen.
On the representation of a larger even integer as the sum of a prime and
the product of at most two primes.
\emph{Scientia Sinica} \textbf{16} (1973), 157--176.

\bibitem{BJS} M. Bordignon, D. R. Johnston and V. Starichkova.
\href{https://doi.org/10.1142/S1793042125501192}{An explicit version of
Chen's theorem and the linear sieve}.
\emph{International Journal of Number Theory} \textbf{21} (2025),
2497--2572.

\bibitem{BS} M. Bordignon and V. Starichkova.
\href{https://doi.org/10.1007/s11139-024-00866-x}{An explicit version of
Chen's theorem assuming the Generalized Riemann Hypothesis}.
\emph{The Ramanujan Journal} \textbf{64} (2024), 1213--1242.

\bibitem{Hubbard} S. Hubbard.
\href{https://hexagonmath.org/2610.00560v4}{A lower explicit threshold
for Chen's theorem under GRH}.
Hexagon preprint 2610.00560v4 (2026).

\bibitem{OSP} T. Oliveira e Silva, S. Herzog and S. Pardi.
\href{https://doi.org/10.1090/S0025-5718-2013-02787-1}{Empirical
verification of the even Goldbach conjecture and computation of prime
gaps up to \(4\cdot10^{18}\)}.
\emph{Mathematics of Computation} \textbf{83} (2014), 2033--2060.

\bibitem{JS} D. R. Johnston and V. V. Starichkova.
\href{https://doi.org/10.1007/s10474-025-01572-w}{Some explicit results
on the sum of a prime and an almost prime}.
\emph{Acta Mathematica Hungarica} \textbf{177} (2025), 163--192.

\bibitem{MV} H. L. Montgomery and R. C. Vaughan.
\href{https://doi.org/10.1112/S0025579300004708}{The large sieve}.
\emph{Mathematika} \textbf{20} (1973), 119--134.

\bibitem{Buthe} J. B\"uthe.
\href{https://doi.org/10.1090/mcom/3264}{An analytic method for bounding
\(\psi(x)\)}.
\emph{Mathematics of Computation} \textbf{87} (2018),~1991--2009.

\bibitem{Schoenfeld} L. Schoenfeld.
\href{https://doi.org/10.1090/S0025-5718-1976-0457374-X}{Sharper bounds
for the Chebyshev functions \(\theta(x)\) and \(\psi(x)\). II}.
\emph{Mathematics of Computation} \textbf{30} (1976), 337--360.

\bibitem{LLS} Y. Lamzouri, X. Li and K. Soundararajan.
\href{https://doi.org/10.1090/S0025-5718-2015-02925-1}{Conditional bounds
for the least quadratic non-residue and related problems}.
\emph{Mathematics of Computation} \textbf{84} (2015), 2391--2412.
\end{thebibliography}
\end{document}